\documentclass[11pt]{amsart}
\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Equality in the ultra-log-concavity inequality for delta-matroids},
  pdfauthor={Yoshitsugu Kojima}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\F}{\mathcal F}
\newcommand{\R}{\mathbb R}
\newcommand{\sm}{\setminus}
\DeclareMathOperator{\rad}{rad}

\newcommand{\CommitHash}{a21314321cda8c1feaa58cf5b947793138928097}
\newcommand{\PalomarID}{PALOMAR-2027-01-03-000102}

\begin{document}

\title{Equality in the ultra-log-concavity inequality for delta-matroids}
\author{Yoshitsugu Kojima}
\thanks{ORCID: \href{https://orcid.org/0009-0001-7629-4055}{0009-0001-7629-4055}.
The proofs and the text were generated primarily by AI systems; see Section~\ref{sec:production}.}
\date{3 January 2027}

\begin{abstract}
Let $a_k$ be the number of independent sets of size $k$ of a delta-matroid on $n$ elements. Larson
conjectured that $k(n-k)a_k^2\ge(k+1)(n-k+1)a_{k-1}a_{k+1}$ for $1\le k<n$, and Correia recently
proved this. We determine all cases of equality: equality holds if and only if there is only one
feasible set, or every subset of every $(k+1)$-element set $B$ is the intersection of $B$ with a feasible
set. In particular, equality for some $k$ implies equality for all smaller $k$. We also treat a
version with weights and a parameter $0\le q\le1$ for multimatroids. The proof follows the
quadratic forms in Correia's argument and determines which vectors in their radicals are possible.
The characterization for delta-matroids has been formalized in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A \emph{delta-matroid} on a finite set $E$ is a nonempty family $\F$ of subsets of $E$, called
\emph{feasible sets}, such that for all $X,Y\in\F$ and $u\in X\mathbin\triangle Y$ there is
$v\in X\mathbin\triangle Y$ with $X\mathbin\triangle\{u,v\}\in\F$; the case $v=u$ is allowed. Let $n=|E|$ and
\begin{equation}\label{eq:ak}
 a_k=\sum_{B\subseteq E,\ |B|=k}|\{F\cap B:F\in\F\}|\qquad(0\le k\le n).
\end{equation}
The set $F\cap B$ records, for each element of $B$, whether it belongs to $F$. So $a_k$ is
the number of ways to choose $k$ elements and to prescribe membership for each of them such that some
feasible set agrees with the prescription. This is the number of independent sets of
size $k$ of the delta-matroid in the sense of \cite{Larson}. Larson \cite[Conjecture~1.5(3)]{Larson}
conjectured that
\begin{equation}\label{eq:main}
 k(n-k)\,a_k^2\ \ge\ (k+1)(n-k+1)\,a_{k-1}a_{k+1}\qquad(1\le k<n),
\end{equation}
together with two weaker inequalities, and noted that equality holds when $|\F|=1$ and when $\F=2^E$.
The conjecture was proved by Correia \cite{Correia}. The cases of equality for general delta-matroids are listed as open
in \cite{CorreiaWeb}. They are as follows.

\begin{theorem}\label{thm:main}
Let $\F$ be a delta-matroid on a set $E$ with $n$ elements and let $1\le k<n$. Then \eqref{eq:main}
holds, with equality if and only if one of the following holds:
\begin{enumerate}
\item[(a)] $|\F|=1$;
\item[(b)] for every $B\subseteq E$ with $|B|=k+1$ and every $T\subseteq B$ there is $F\in\F$ with
$F\cap B=T$.
\end{enumerate}
\end{theorem}

Condition (b) for $k$ implies condition (b) for all smaller $k$, and for $k=n-1$ it says that $\F=2^E$.

\begin{corollary}\label{cor:chain}
If equality holds in \eqref{eq:main} for some $k$, then it holds for all smaller $k\ge1$.
For $n\ge2$, equality holds for all $1\le k<n$ if and only if $|\F|=1$ or $\F=2^E$.
\end{corollary}

\begin{example}
The subsets of $E$ of even size form a delta-matroid. It satisfies (b) if and only if $k\le n-2$. For
$n=3$ one has $(a_0,a_1,a_2,a_3)=(1,6,12,4)$; both sides of \eqref{eq:main} are $72$ for $k=1$, and they are
$288$ and $144$ for $k=2$.
\end{example}

\subsection*{A version with weights}
For each $i\in E$ let $\Omega_i$ be a finite nonempty set of \emph{choices} with weights
$\lambda_{i,s}>0$ $(s\in\Omega_i)$, and put $L_i=\sum_{s\in\Omega_i}\lambda_{i,s}$. For every
$\sigma=(\sigma_i)_{i\in E}\in\prod_i\Omega_i$ let $\nu_\sigma\colon2^E\to\{0,1,2,\dots\}$ be the
nullity function of a matroid on $E$, that is, $\nu_\sigma(B)=|B|-r_\sigma(B)$ with the rank function
$r_\sigma$. We assume that $\nu_\sigma(B)$ depends only on the choices $\sigma_i$ with $i\in B$. For
$0\le q\le1$, with $0^0=1$, let
\begin{equation}\label{eq:cB}
 c(B)=\sum_{(\sigma_i)\in\prod_{i\in B}\Omega_i}\Bigl(\prod_{i\in B}\lambda_{i,\sigma_i}\Bigr)
 q^{\nu_\sigma(B)},\qquad a_k=\sum_{|B|=k}c(B).
\end{equation}
Multimatroids in the sense of Bouchet \cite{Bouchet} satisfy these assumptions. We call $\sigma$ \emph{independent on $B$}
if $\nu_\sigma(B)=0$. For $s\in\Omega_i$ write $\sigma^{i\to s}$ for the result of replacing $\sigma_i$
by $s$.

\begin{theorem}\label{thm:weighted}
In this situation let $1\le k<n$. Then \eqref{eq:main} holds for the numbers $a_k$ in \eqref{eq:cB}. Moreover:
\begin{enumerate}
\item[(i)] Let $q=0$ and $a_{k+1}>0$, and suppose that every $\sigma$ is independent on every
one-element set. Then equality holds if and only if all $L_i$ are equal and every $\sigma$ is
independent on every set of size $k+1$.
\item[(ii)] Let $0<q<1$. Then equality holds if and only if for all $A\subseteq E$ with
$|A|=k+1$ and all $\sigma$
\begin{equation}\label{eq:modular}
 \nu_\sigma(A)+\nu_\sigma(A\sm\{i,j\})=\nu_\sigma(A\sm\{i\})+\nu_\sigma(A\sm\{j\})
 \qquad(i,j\in A,\ i\ne j),
\end{equation}
and there is a number $\ell$ such that for all these $A$ and $\sigma$ and all $i\in A$
\begin{equation}\label{eq:ell}
 \sum_{s\in\Omega_i}\lambda_{i,s}\,q^{\nu_{\sigma^{i\to s}}(A)-\nu_\sigma(A\sm\{i\})}=\ell.
\end{equation}
\end{enumerate}
\end{theorem}

The inequality in Theorem~\ref{thm:weighted} is due to Correia \cite{Correia}; he states it for multimatroids, with weights that may be zero, and his proof applies in the present generality. For $q=1$ the nullities play no role,
$c(B)=\prod_{i\in B}L_i$, and equality holds if and only if all $L_i$ are equal, by the classical case of
equality in Newton's inequalities for positive numbers. In (i), dependent
one-element choices may be removed beforehand, because they do not contribute to $c(B)$ when $q=0$, as long
as every $i$ keeps at least one choice.

\subsection*{Outline}
Correia attaches to $\F$ a homogeneous polynomial and proves that it is Lorentzian, by averaging over
the choices one coordinate at a time. He also gives a self-contained version of the proof in terms of quadratic forms
\cite[Section~3]{Correia}. The proof of the inequality below is a variant of this version, and its three
main steps (a quadratic test for a fixed $\sigma$, averaging, and passage to larger sets) are taken from there. We write it
out because the equality cases depend on the details. It uses explicit
bilinear forms $H_B$, $|B|\ge k+1$, which correspond to Hessian matrices of derivatives of the polynomial.
Section~\ref{sec:forms} collects facts on forms with one positive direction, and
Section~\ref{sec:HB} shows that all $H_B$ have this property, which gives the inequality.
The new part begins in Section~\ref{sec:down}.
In the case of equality the radical of $H_E$ contains a vector with a nonzero
coordinate in a distinguished direction. Section~\ref{sec:down} shows that this
vector lies in the radical of every $H_A$ with $|A|=k+1$ and, after a correction, in the
radical of the forms belonging to single choices $\sigma$. Section~\ref{sec:equality} evaluates this condition.

\section{Forms with one positive direction}\label{sec:forms}

Let $V$ be a real vector space and $H$ a symmetric bilinear form on $V$. We say that $H$ has
\emph{property (P)} if
\[
 H(p,p)>0,\quad H(p,v)=0\quad\Longrightarrow\quad H(v,v)\le0\qquad(p,v\in V).
\]
Equivalently, $H$ is not positive definite on any two-dimensional subspace. Let $\rad H$ be the set of
all $v$ with $H(v,\cdot)=0$.

\begin{lemma}\label{lem:P}
Let $H$ be a symmetric bilinear form on $V$.
\begin{enumerate}
\item[(a)] If there is $w\in V$ such that $H(x,x)\le0$ whenever $H(w,x)=0$, then $H$ has property (P).
\end{enumerate}
Now suppose that $H$ has property (P).
\begin{enumerate}
\item[(b)] If $H(p,p)>0$, then $H(p,p)H(x,x)\le H(p,x)^2$ for all $x$. If moreover $H(p,v)=0$ and
$H(v,v)=0$, then $v\in\rad H$.
\item[(c)] If $H(e,e)=0$ and $e\notin\rad H$, then $H(x,x)\le0$ whenever $H(e,x)=0$. If moreover
$H(e,v)=0$ and $H(v,v)=0$, then $v-te\in\rad H$ for some $t\in\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose $H(p,p)>0$, $H(p,v)=0$ and $H(v,v)>0$. The vector $x=H(w,v)p-H(w,p)v$ satisfies $H(w,x)=0$, so
$0\ge H(x,x)=H(w,v)^2H(p,p)+H(w,p)^2H(v,v)$. Hence $H(w,p)=0$, and then $H(p,p)\le0$, a
contradiction.

(b) For the first claim apply property (P) to $x-\frac{H(p,x)}{H(p,p)}p$. For the second, $H$ is
negative semidefinite on $\{x:H(p,x)=0\}$, so by the Cauchy--Schwarz inequality $v$ is orthogonal to this
subspace. It is also orthogonal to $p$, and these span $V$.

(c) If $H(e,x)=0$ and $H(x,x)>0$, then (b) with $p=x$ and $v=e$ gives $e\in\rad H$, a contradiction. For the
second claim choose $x$ with $H(e,x)\ne0$ and let $p=x+se$. Then $H(p,p)=H(x,x)+2sH(e,x)$ is positive for
suitable $s$, and $H(p,e)=H(x,e)\ne0$. With $t=H(p,v)/H(p,e)$ the vector $v-te$ is orthogonal to $p$ and
$H(v-te,v-te)=0$, so (b) applies.
\end{proof}

\begin{lemma}\label{lem:average}
Let $H_s$ $(s\in S)$ be finitely many symmetric forms on $V$ with property (P), let $p_s>0$ and
$H=\sum_sp_sH_s$. Let $e\in V$ be such that $H_s(e,\cdot)=r$ is the same nonzero
linear form for all $s$, and $r(e)=0$. Suppose $\sum_sp_s=1$.
\begin{enumerate}
\item[(a)] $H$ has property (P).
\item[(b)] If $v\in\rad H$, then for every $s$ there is $t_s\in\R$ with $v-t_se\in\rad H_s$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:P}(c), $H_s(x,x)\le0$ for all $s$ whenever $r(x)=0$. Since $H(e,\cdot)=r$, this gives (a) by
Lemma~\ref{lem:P}(a) with $w=e$. In (b), $r(v)=H(e,v)=0$, so all $H_s(v,v)\le0$. Their weighted sum
$H(v,v)$ is zero, hence $H_s(v,v)=0$ for all $s$, and Lemma~\ref{lem:P}(c) applies.
\end{proof}

The next lemma is a local-to-global principle; compare \cite[Proposition~3.1]{Correia}.

\begin{lemma}\label{lem:local}
Let $H$ be a symmetric bilinear form on $V$, let $e_1,\dots,e_m\in V$ and $w=e_1+\dots+e_m$. Suppose that
$M_{ij}=H(e_i,e_j)$ is positive for $i\ne j$ and nonnegative for $i=j$, that $D_i=H(e_i,w)>0$, and that
\begin{equation}\label{eq:local}
 H(x,x)\le\sum_{i=1}^m\frac{H(e_i,x)^2}{D_i}\qquad(x\in V).
\end{equation}
Then $H$ has property (P). More precisely, $H(x,x)\le0$ whenever $H(w,x)=0$.
\end{lemma}

\begin{proof}
On $\R^m$ use the inner product $\langle y,y'\rangle=\sum_iD_iy_iy'_i$ and $N(y)=\langle y,y\rangle$. The map
$(Py)_i=D_i^{-1}\sum_jM_{ij}y_j$ is self-adjoint, and $P\mathbf 1=\mathbf 1$ since $D_i=\sum_jM_{ij}$. We have
\[
 \sum_{i,j}M_{ij}(y_i\pm y_j)^2=2N(y)\pm2\langle y,Py\rangle .
\]
With the sign $+$ this shows that all eigenvalues of $P$ are at least $-1$. Let $Py=\mu y$ with $\mu>0$, $y\ne0$.
For $x=\sum_iy_ie_i$ we have $H(e_i,x)=D_i(Py)_i$, and \eqref{eq:local} becomes
$\mu N(y)\le\mu^2N(y)$, so $\mu\ge1$. The displayed identity with the sign $-$ now shows that
$\sum_{i,j} M_{ij}(y_i-y_j)^2\le0$, so $y$ is constant. Hence $P$ maps
$\mathbf 1^\perp$ to itself, with all eigenvalues in $[-1,0]$.

Now let $H(w,x)=0$ and suppose $H(x,x)>0$. Let $y_i=H(e_i,x)/D_i$. Then $\langle\mathbf 1,y\rangle=H(w,x)=0$, and
\eqref{eq:local} says $H(x,x)\le N(y)$. Put $x'=x+\sum_iy_ie_i$. Then $H(w,x')=\langle\mathbf 1,y\rangle=0$, and the vector
belonging to $x'$ is $y'=y+Py$. Since $1+P$ has its eigenvalues on $\mathbf 1^\perp$ in $[0,1]$, we get
$N(y')\le N(y)$. On the other hand
\[
 H(x',x')=H(x,x)+2N(y)+\langle y,Py\rangle\ge H(x,x)+N(y)\ge2H(x,x).
\]
Iterating, we find $2^jH(x,x)\le N(y)$ for all $j$, a contradiction. The first claim follows from
Lemma~\ref{lem:P}(a).
\end{proof}

\section{The forms \texorpdfstring{$H_B$}{H\_B} and the inequality}\label{sec:HB}

Fix $1\le k<n$. Let $V$ be the real vector space with basis $z$ and $e_i$ $(i\in E)$. For a function
$c\colon2^E\to\R$ and $B\subseteq E$ let $a_j(B)=\sum_{C\subseteq B,|C|=j}c(C)$. For $|B|\ge k+1$
let $H_B=H_B^c$ be the symmetric form with
\begin{gather*}
 H_B(z,z)=k(k+1)\,a_{k+1}(B),\qquad H_B(z,e_i)=k\,a_k(B\sm\{i\})\quad(i\in B),\\
 H_B(e_i,e_j)=a_{k-1}(B\sm\{i,j\})\quad(i,j\in B,\ i\ne j),
\end{gather*}
all other values on pairs of basis vectors being zero. Let $w_B=\sum_{i\in B}e_i$ and $m=|B|$. Counting how often a set
$C$ occurs gives
\begin{align}
 (m-k-1)\,H_B&=\sum_{i\in B}H_{B\sm\{i\}}&&(m\ge k+2),\label{eq:sum}\\
 H_{B\sm\{i\}}(w_B,x)&=(m-k-1)\,H_B(e_i,x)&&(m\ge k+2,\ i\in B,\ x\in V),\label{eq:row}\\
 H_B(w_B,w_B)&=(m-k)(m-k+1)\,a_{k-1}(B),&&H_B(z,w_B)=k(m-k)\,a_k(B).\label{eq:values}
\end{align}

\begin{lemma}\label{lem:up}
Suppose $c(C)>0$ for all $C$. If $H_A$ has property (P) for all $A$ with $|A|=k+1$, then $H_B$ has property
(P) for all $B$ with $|B|\ge k+1$.
\end{lemma}

\begin{proof}
We use induction on $m=|B|\ge k+2$. Let $D_i=H_B(e_i,w_B)$, which is positive. By \eqref{eq:row}, the number
$H_{B\sm\{i\}}(w_B,w_B)=(m-k-1)D_i$ is positive, so Lemma~\ref{lem:P}(b) and \eqref{eq:row} give
\[
 H_{B\sm\{i\}}(x,x)\le(m-k-1)\,\frac{H_B(e_i,x)^2}{D_i}.
\]
Summing over $i\in B$ and using \eqref{eq:sum} we obtain \eqref{eq:local} for $H_B$ and the vectors $e_i$ $(i\in B)$.
Lemma~\ref{lem:local} applies.
\end{proof}

We now consider the situation of Theorem~\ref{thm:weighted}. The next two lemmas correspond to \cite[Sections~2 and~3.1]{Correia}. For $\sigma\in\prod_i\Omega_i$ let
\[
 c_\sigma(B)=q^{\nu_\sigma(B)}\prod_{i\in B}L_i,
\]
and choose $\sigma$ at random, each $\sigma_i$ independently taking the value $s$ with probability $\lambda_{i,s}/L_i$.
Then $c(B)$ in \eqref{eq:cB} is the mean of $c_\sigma(B)$. Accordingly $H_B$ is the mean of the
forms $H_B^\sigma$ belonging to $c_\sigma$.

We use the following facts about a matroid with nullity function $\nu$ and a set $A$. For $i\ne j$ in $A$ let
\[
 \varepsilon_{ij}=\nu(A)+\nu(A\sm\{i,j\})-\nu(A\sm\{i\})-\nu(A\sm\{j\}).
\]
The function $r^*(X)=\nu(A)-\nu(A\sm X)$ on subsets of $A$ is the rank function of a matroid (the dual of the restriction
to $A$), and $\varepsilon_{ij}=r^*(\{i\})+r^*(\{j\})-r^*(\{i,j\})$. So $\varepsilon_{ij}=1$ if $i,j$ are parallel non-loops of
that matroid, and $\varepsilon_{ij}=0$ otherwise. Therefore $A$ is partitioned into classes such that $\varepsilon_{ij}=1$ if and only if the distinct elements
$i,j$ are in the same class.

\begin{lemma}\label{lem:vertex}
Let $0<q\le1$, $|A|=k+1$ and $\sigma\in\prod_i\Omega_i$. Then $H_A^\sigma$ has property (P). Let
$t_i=c_\sigma(A\sm\{i\})/c_\sigma(A)$ for $i\in A$, and let $\mathcal P$ be the above partition of $A$ for
$\nu=\nu_\sigma$. If $x=x_0z+\sum_ix_ie_i$ satisfies $H_A^\sigma(z,x)=0$, then with $y_i=t_ix_i$
\begin{equation}\label{eq:quadratic}
 (k+1)x_0+\sum_{i\in A}y_i=0,\qquad
 \frac{H_A^\sigma(x,x)}{c_\sigma(A)}=\frac{(\sum_{i\in A}y_i)^2}{k+1}-q\sum_{i\in A}y_i^2
 -(1-q)\sum_{P\in\mathcal P}\Bigl(\sum_{i\in P}y_i\Bigr)^2 .
\end{equation}
\end{lemma}

\begin{proof}
Write $a=c_\sigma(A)$. The definition of $\varepsilon_{ij}$ gives $c_\sigma(A\sm\{i,j\})=a\,q^{\varepsilon_{ij}}t_it_j$, so
\[
 H_A^\sigma(z,z)=k(k+1)a,\qquad H_A^\sigma(z,e_i)=k\,a\,t_i,\qquad H_A^\sigma(e_i,e_j)=a\,q^{\varepsilon_{ij}}t_it_j .
\]
The first equation in \eqref{eq:quadratic} is $H_A^\sigma(z,x)=0$. Let $Y=\sum_{i\in A}y_i$. Since
$q^{\varepsilon}=1-(1-q)\varepsilon$ for $\varepsilon\in\{0,1\}$,
\[
 \sum_{i\ne j}q^{\varepsilon_{ij}}y_iy_j
 =Y^2-q\sum_{i\in A}y_i^2-(1-q)\sum_{P\in\mathcal P}\Bigl(\sum_{i\in P}y_i\Bigr)^2 .
\]
Adding $k(k+1)x_0^2+2kx_0Y=-\frac{k}{k+1}Y^2$ gives the second equation. By the Cauchy--Schwarz inequality, both
$\sum_iy_i^2$ and $\sum_P(\sum_{i\in P}y_i)^2$ are at least $Y^2/(k+1)$, because $\mathcal P$ has at most $k+1$ classes. So
$H_A^\sigma(x,x)\le0$, and Lemma~\ref{lem:P}(a) with $w=z$ shows property (P).
\end{proof}

For $I\subseteq E$ and choices $(\sigma_i)_{i\in I}$ let $H_A^{\sigma,I}$ be the mean of the forms
$H_A^\tau$ over random $\tau$ as above, conditioned on $\tau_i=\sigma_i$ for $i\in I$. Thus $H_A^{\sigma,E}=H_A^\sigma$ and
$H_A^{\sigma,\emptyset}=H_A$.

\begin{lemma}\label{lem:PA}
Let $0\le q\le1$. All forms $H_A^{\sigma,I}$ with $|A|=k+1$, and all forms $H_B$ with $|B|\ge k+1$, have property (P).
\end{lemma}

\begin{proof}
First let $q>0$. We use induction on $|E\sm I|$, starting with Lemma~\ref{lem:vertex}. Let $i\in E\sm I$. Then
$H_A^{\sigma,I}$ is a mean of forms $H_s=H_A^{\sigma^{i\to s},I\cup\{i\}}$ $(s\in\Omega_i)$ with positive weights. If
$i\notin A$, all $H_s$ are equal. If $i\in A$, then
\begin{equation}\label{eq:common}
 H_s(e_i,z)=k\,\bar c(A\sm\{i\}),\qquad H_s(e_i,e_j)=\bar c(A\sm\{i,j\}),\qquad H_s(e_i,e_i)=0,
\end{equation}
where $\bar c$ is the conditional mean of $c_\tau$; these numbers do not depend on $s$, because they involve only sets
without $i$. As $\bar c>0$, Lemma~\ref{lem:average}(a) with $e=e_i$ applies. In particular all $H_A$ have property (P), and so
do all $H_B$ by Lemma~\ref{lem:up}.

The entries of the forms are continuous functions of $q\in[0,1]$. If a form with $q=0$ were positive
definite on a two-dimensional subspace, the same would hold for small $q>0$. So property (P) holds for $q=0$ too.
\end{proof}

\begin{proof}[Proof of the inequality in Theorem~\ref{thm:weighted}]
Let $w=w_E$. We have $H_E(w,w)H_E(z,z)\le H_E(w,z)^2$. Indeed, this is Lemma~\ref{lem:P}(b) if
$H_E(w,w)>0$, and it is trivial if $H_E(w,w)=0$. By \eqref{eq:values} it reads
\[
 (n-k)(n-k+1)a_{k-1}\cdot k(k+1)a_{k+1}\le k^2(n-k)^2a_k^2 .
\]
Division by $k(n-k)$ gives \eqref{eq:main}.
\end{proof}

\section{Passing the radical down}\label{sec:down}

In this section, and in the ``only if'' parts of Section~\ref{sec:equality}, we suppose that equality holds in \eqref{eq:main} and $a_{k+1}>0$. Then $a_{k-1}$ and $a_k$ are positive as well: this is clear
for $q>0$, and for $q=0$ it holds because independence passes to subsets. By \eqref{eq:values}, $H_E(w,w)$ and $H_E(w,z)$ are positive, where $w=w_E$. Let
\[
 v=z-\gamma w,\qquad \gamma=\frac{H_E(w,z)}{H_E(w,w)}>0 .
\]
Then $H_E(w,v)=0$, and equality in \eqref{eq:main} means $H_E(v,v)=0$. By Lemma~\ref{lem:P}(b), $v\in\rad H_E$.

\begin{lemma}\label{lem:down}
We have $v\in\rad H_B$ for all $B\subseteq E$ with $|B|\ge k+1$.
\end{lemma}

\begin{proof}
Remove the elements of $E\sm B$ one after the other. Suppose $v\in\rad H_B$ with $m=|B|\ge k+2$. For $i\in B$ let $H_i=H_{B\sm\{i\}}$. By
\eqref{eq:row}, $H_i(w_B,v)=0$. We claim that $H_i(v,v)\le0$, and that $H_i(v,v)=0$ implies $v\in\rad H_i$. If $H_i(w_B,w_B)>0$, this follows from
Lemma~\ref{lem:P}(b). Otherwise
\[
 0=H_i(w_B,w_B)=(m-k-1)(m-k)\,a_{k-1}(B\sm\{i\})
\]
by \eqref{eq:values}, as $H_i(e_i,\cdot)=0$. Then $q=0$, no $\sigma$ is independent on a subset of $B\sm\{i\}$ with at least $k-1$ elements, and $H_i=0$. This proves the
claim. By \eqref{eq:sum}, $\sum_{i\in B}H_i(v,v)=0$, so $H_i(v,v)=0$ and $v\in\rad H_i$ for all $i\in B$.
\end{proof}

\begin{lemma}\label{lem:fix}
Let $|A|=k+1$, $I\subseteq E$, $i\in A\sm I$, and let $\sigma\in\prod_j\Omega_j$. If $q=0$, suppose that
$\sigma$ is independent on $A\sm\{i\}$. Let $u\in\rad H_A^{\sigma,I}$. Then for every $s\in\Omega_i$ there is $t\in\R$ such
that $u-te_i$ lies in $\rad H_A^{\sigma^{i\to s},I\cup\{i\}}$.
\end{lemma}

\begin{proof}
By \eqref{eq:common} the forms $H_s$ have the same values $r(x)=H_s(e_i,x)$, and $r(e_i)=0$. Moreover $r(z)=k\,\bar c(A\sm\{i\})>0$, since
$\sigma$ has positive conditional probability and contributes a positive amount. Lemma~\ref{lem:average}(b) applies.
\end{proof}

If $i\in E\sm(A\cup I)$, then trivially $\rad H_A^{\sigma,I}=\rad H_A^{\sigma^{i\to s},I\cup\{i\}}$ for all $s$. So, starting with
$v\in\rad H_A$, we may fix the choices one after the other. The coefficient of $z$ in the vector remains equal to $1$, and
fixing the choice at $i$ changes only the coefficient of $e_i$.

\section{The cases of equality}\label{sec:equality}

\subsection{The case \texorpdfstring{$q=0$}{q=0}}
We prove Theorem~\ref{thm:weighted}(i). Suppose first that equality holds, and use the notation of the preceding section.

\emph{Step 1: For every $A$ with $|A|=k+1$ there is $\sigma$ that is independent on $A$,} that is, $c(A)>0$. As $a_{k+1}>0$, this
is true for some $A_0$. Any other $A$ can be reached from $A_0$ by exchanging one element at a time, so let $c(A')>0$ and
$A=(A'\sm\{i\})\cup\{j\}$. Then $a_k(A)\ge c(A'\sm\{i\})>0$. From $H_A(z,v)=0$ and \eqref{eq:values} with $m=k+1$ we get
\begin{equation}\label{eq:zrow}
 k(k+1)\,c(A)=\gamma\,k\,a_k(A),
\end{equation}
so $c(A)>0$.

\emph{Step 2: The equations for one $\sigma$.} Let $|A|=k+1$ and let $u=z+\sum_iu_ie_i\in\rad H_A^\sigma$. Put
$\iota(B)=1$ if $\sigma$ is independent on $B$, and $\iota(B)=0$ otherwise, so that $c_\sigma(B)=\iota(B)\prod_{i\in B}L_i$. With $y_i=u_i/L_i$ the equations
$H_A^\sigma(z,u)=0$ and $H_A^\sigma(e_i,u)=0$ become
\begin{align}
 (k+1)\,\iota(A)+\sum_{j\in A}\iota(A\sm\{j\})\,y_j&=0,\label{eq:rz}\\
 k\,\iota(A\sm\{i\})+\sum_{j\in A\sm\{i\}}\iota(A\sm\{i,j\})\,y_j&=0\qquad(i\in A).\label{eq:ri}
\end{align}
If $\sigma$ is independent on $A$, all values of $\iota$ are $1$. Subtracting \eqref{eq:ri} from \eqref{eq:rz} gives $y_i=-1$ for all $i\in A$.

\emph{Step 3: If $\sigma$ is independent on $A$, $|A|=k+1$, and $\tau=\sigma^{i\to s}$ for some $i\in A$, then $\tau$ is independent on
$A$.} Start with $v\in\rad H_A$ and use Lemma~\ref{lem:fix} to fix the choices $\sigma_j$ for all $j\ne i$. This gives a vector $u$ with
coefficient $1$ at $z$ in the radical of $H_A^{\sigma,E\sm\{i\}}$. Applying the lemma once more, with the two values $\sigma_i$ and $s$, we obtain vectors
$u-te_i\in\rad H_A^\sigma$ and $u-t'e_i\in\rad H_A^\tau$. By Step~2 for $\sigma$, $u_j/L_j=-1$ for all $j\in A\sm\{i\}$. Let $y_j$
be the numbers belonging to $u-t'e_i$ and $\tau$, so $y_j=-1$ for $j\in A\sm\{i\}$.

Suppose that $\tau$ is not independent on $A$. It is independent on $A\sm\{i\}$, since it agrees with $\sigma$ there. Hence $A$ contains exactly
one circuit $C$ of the matroid of $\tau$, and $i\in C$. By assumption $C\ne\{i\}$, so there is
$j\in C$ with $j\ne i$, and $\tau$ is independent on $A\sm\{j\}$ and on all its subsets. Equation \eqref{eq:ri} for $\tau$ and $j$ gives
\[
 0=k+\sum_{l\in A\sm\{j\}}y_l=k+y_i-(k-1),
\]
so $y_i=-1$ too. Now \eqref{eq:rz} for $\tau$ says that $-\sum_{l\in A}\iota(A\sm\{l\})=0$, contradicting $\iota(A\sm\{i\})=1$.

\emph{Step 4: Conclusion.} By Steps~1 and~3, changing one choice at a time, every $\sigma$ is independent on every $A$ with $|A|=k+1$. Hence
$c(B)=\prod_{i\in B}L_i$ for $|B|\le k+1$. For $|A|=k+1$ the equations $H_A(z,v)=0$ and $H_A(e_i,v)=0$ are
\[
 k+1=\gamma\sum_{j\in A}\frac1{L_j},\qquad k=\gamma\sum_{j\in A\sm\{i\}}\frac1{L_j}\qquad(i\in A).
\]
So $L_i=\gamma$ for all $i\in A$, and therefore for all $i\in E$.

Conversely, if all $L_i$ are equal to $L$ and every $\sigma$ is independent on every set of size $k+1$, then $a_j=\binom njL^j$ for $j\le k+1$. Since
$(j+1)\binom n{j+1}=(n-j)\binom nj$, equality holds in \eqref{eq:main}. \qed

\subsection{Proof of Theorem~\ref{thm:main}}
For $i\in E$ let $\Omega_i=\{\,|F\cap\{i\}|:F\in\F\}\subseteq\{0,1\}$, with all weights equal to $1$, and $q=0$. For
$\sigma\in\prod_i\Omega_i$ and $B\subseteq E$ let $\nu_\sigma(B)$ be the least number, over all $F\in\F$, of elements $i\in B$ with $|F\cap\{i\}|\ne\sigma_i$.
It is well known that $|B|-\nu_\sigma(B)$, the largest number of agreements on $B$, is the rank function of a matroid; see
\cite[Lemma~2.1]{Correia}, and \cite{Bouchet,Larson}. The value $\nu_\sigma(B)$ depends only on the choices in $B$. A choice of $\sigma_i$ $(i\in B)$ is independent on $B$ if and only if it
describes a set $F\cap B$ with $F\in\F$. So $c(B)$ is the number of these sets, and the numbers $a_k$ in \eqref{eq:cB} agree with
\eqref{eq:ak}. By the definition of $\Omega_i$, every $\sigma$ is independent on every one-element set, and $a_{k+1}>0$ since $\F\ne\emptyset$. Theorem~\ref{thm:weighted}
gives \eqref{eq:main}, with equality if and only if
all $L_i=|\Omega_i|$ are equal and every $\sigma$ is independent on every set of size $k+1$. If all $L_i=1$, the family
$\F$ has only one member, and the second condition holds automatically. If all $L_i=2$, the second condition is (b). Finally, (b)
implies that all $L_i=2$, and (a) implies that all $L_i=1$. \qed

\subsection{The case \texorpdfstring{$0<q<1$}{0<q<1}}
We prove Theorem~\ref{thm:weighted}(ii). Now $c(B)>0$ for all $B$. Suppose that equality holds.
Let $|A|=k+1$ and $\sigma\in\prod_i\Omega_i$. By Lemma~\ref{lem:fix} there is $u\in\rad H_A^\sigma$ with coefficient
$1$ at $z$. Use the notation of Lemma~\ref{lem:vertex} for $x=u$, and let $Y=\sum_{i\in A}y_i$. Then $Y=-(k+1)\ne0$, and
the right-hand side of \eqref{eq:quadratic} is zero. Since
\[
 \sum_{i\in A}y_i^2\ge\frac{Y^2}{k+1},\qquad \sum_{P\in\mathcal P}\Bigl(\sum_{i\in P}y_i\Bigr)^2\ge\frac{Y^2}{|\mathcal P|}
\]
and $1-q>0$, we must have $|\mathcal P|=k+1$. So all classes are single elements, all $\varepsilon_{ij}$ vanish, and this is \eqref{eq:modular}.

Let $\ell_i(A,\sigma)$ be the left-hand side of \eqref{eq:ell}. We claim that \eqref{eq:modular} implies that
$\ell_i(A,\sigma)$ depends only on $i$. By \eqref{eq:modular} for $\sigma^{i\to s}$, for each $j\in A\sm\{i\}$ the exponent in \eqref{eq:ell} is equal to
\[
 \nu_{\sigma^{i\to s}}(A\sm\{j\})-\nu_\sigma(A\sm\{i,j\}).
\]
This involves only $A\sm\{j\}$ and the choices there. So $\ell_i(A,\sigma)$ does not change if $\sigma_j$ is changed, or if $j$ is replaced in $A$ by an element
outside $A$. All sets of size $k+1$ containing $i$ are connected by such exchanges, which proves the claim. Write $\ell_i=\ell_i(A,\sigma)$. Summing first over the
choice at $i$ in \eqref{eq:cB} we get
\begin{equation}\label{eq:factor}
 c(A)=\ell_i\,c(A\sm\{i\}),\qquad c(A\sm\{j\})=\ell_i\,c(A\sm\{i,j\})\qquad(i,j\in A,\ i\ne j,\ |A|=k+1).
\end{equation}
Dividing $H_A(z,v)=0$ and $H_A(e_i,v)=0$ by $k\,c(A)$ and $c(A\sm\{i\})$, respectively, and using \eqref{eq:factor}, we obtain
\[
 k+1=\gamma\sum_{j\in A}\frac1{\ell_j},\qquad k=\gamma\sum_{j\in A\sm\{i\}}\frac1{\ell_j}\qquad(i\in A),
\]
hence $\ell_i=\gamma$ for all $i$. This is \eqref{eq:ell} with $\ell=\gamma$.

Conversely, suppose that \eqref{eq:modular} and \eqref{eq:ell} hold. Then \eqref{eq:factor} holds with all $\ell_i=\ell$. Sum the first
equation over all $A$ and $i\in A$. In the second equation, $B=A\sm\{j\}$ is an arbitrary set of size $k$, and $i$ is an arbitrary element of $B$; sum over all $B$
and $i\in B$. This gives
\[
 (k+1)\,a_{k+1}=\ell\,(n-k)\,a_k,\qquad k\,a_k=\ell\,(n-k+1)\,a_{k-1}.
\]
Therefore $\ell\,(k+1)(n-k+1)a_{k-1}a_{k+1}=(n-k)\ell\,a_k\cdot k\,a_k$, and dividing by $\ell>0$ gives equality in \eqref{eq:main}. \qed

\section{Formal verification}\label{sec:lean}

\begin{sloppypar}
Theorem~\ref{thm:main} has been formalized in Lean~4 with Mathlib. The source is available at
\begin{center}
\url{https://github.com/YK-math/delta-matroid-equality}
\end{center}
(commit \texttt{\CommitHash}), and this commit is registered in the Palomar registry as \mbox{\PalomarID}. The theorems are
\texttt{DME.traceLevel\_\allowbreak inequality} and \texttt{DME.traceLevel\_\allowbreak equality}. The formal proof follows the
argument of this paper, and also includes the fact that $\nu_\sigma$ is a matroid nullity. The library contains the following parts of
Theorem~\ref{thm:weighted}, which are not among the registered statements: the inequality (\texttt{DME.newton\_\allowbreak ineq}), the
condition for equality in (i) in the direction ``only if'' (\texttt{DME.equality\_\allowbreak independent}), and (ii)
(\texttt{DME.equality\_\allowbreak weighted}). In these three statements the weights are written as $\lambda_{i,s}=L_ip_{i,s}$ with $\sum_sp_{i,s}=1$, and $p_{i,s}=0$ is allowed. The direction ``if'' in (i) is formalized only for delta-matroids. The proofs use only the standard axioms
\texttt{propext}, \texttt{Quot.sound} and \texttt{Classical.choice}, and contain no \texttt{sorry}; the file
\texttt{Challenge.lean} only lists the statements, with \texttt{sorry} in place of the proofs. Corollary~\ref{cor:chain}, the example,
the remarks on $q=1$ and the account of the literature are not part of the formalization.
\end{sloppypar}

\section{Literature and production}\label{sec:production}

The conjecture number of \cite{Larson} refers to the third arXiv version; the published version was not
compared with it. The inequality \eqref{eq:main} is due to Correia \cite{Correia}, whose paper is an unrefereed preprint accompanied by a
Lean formalization. The proof of the inequality in Sections~\ref{sec:forms} and~\ref{sec:HB} is a variant of
the argument in that paper: Lemma~\ref{lem:average}(a) is its Lemma~2.2, Lemma~\ref{lem:vertex} is its quadratic test in Section~3.1, and
Lemma~\ref{lem:local} and its use in Lemma~\ref{lem:up} play the role of its Proposition~3.1. Such local-to-global
principles are standard in the theory of Lorentzian and log-concave polynomials
\cite{ALOV,BrandenHuh}. Correia's Lean formalization is registered in the Palomar registry \cite{CorreiaPalomar}. That code was not used; its statements about equality, which were read, concern only the cases
$|\F|=1$ and $\F=2^E$. A limited search in December 2026 and January 2027 (arXiv, Zenodo, GitHub, and the Palomar registry) found no earlier
characterization of the equality cases. No claim of priority is made.

Theorem~\ref{thm:main}, the equality conditions in Theorem~\ref{thm:weighted}, an informal proof based on Lorentzian polynomials, and Lean code for some
steps of linear algebra were generated with the AI system Astra~6.3 at the request of the author. Claude Opus~5.6 (Anthropic) checked the
argument, replaced the use of Lorentzian polynomials by the argument with quadratic forms given here, wrote the rest of the Lean development, and wrote this paper.
It also compared Theorem~\ref{thm:main} with direct counts for all delta-matroids on at most four elements. No human expert has checked the work, and it has not
been peer reviewed.


\begin{thebibliography}{9}

\bibitem{ALOV}
N.~Anari, K.~Liu, S.~Oveis Gharan and C.~Vinzant,
\emph{Log-concave polynomials III: Mason's ultra-log-concavity conjecture for independent sets of matroids},
\href{https://arxiv.org/abs/1811.01600}{arXiv:1811.01600}.

\bibitem{Bouchet}
A.~Bouchet,
\emph{Multimatroids I. Coverings by independent sets},
SIAM J. Discrete Math. \textbf{10} (1997), 626--646.

\bibitem{BrandenHuh}
P.~Br\"and\'en and J.~Huh,
\emph{Lorentzian polynomials},
Ann. of Math. (2) \textbf{192} (2020), 821--891.
\href{https://arxiv.org/abs/1902.03719}{arXiv:1902.03719}.

\bibitem{Correia}
T.~Correia,
\emph{Ultra-log-concavity of independent sets of delta-matroids and multimatroids via sign-averaged Lorentzian polynomials},
version~2, Zenodo, 18 December 2026.
\href{https://doi.org/10.5281/zenodo.25388541}{doi:10.5281/zenodo.25388541}.

\bibitem{CorreiaPalomar}
T.~Correia,
Lean~4 formalization of \cite{Correia},
Palomar registry, \mbox{PALOMAR-2027-01-01-000191}, 1 January 2027.
\url{https://palomar-registry.org/entry.html?id=PALOMAR-2027-01-01-000191&version=1}.

\bibitem{CorreiaWeb}
T.~Correia,
web page on \cite{Correia}, accessed 26 December 2026.
\url{https://www.tomdco.com/research/delta-matroid-ultra-log-concavity}.

\bibitem{Larson}
M.~Larson,
\emph{Rank functions and invariants of delta-matroids},
Electron. J. Combin. \textbf{32} (2025), no.~2, Paper P2.4.
\href{https://arxiv.org/abs/2305.01008v3}{arXiv:2305.01008v3}.

\end{thebibliography}
\end{document}